\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=158mm,textheight=243mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,microtype,needspace,array,tabularx,graphicx}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,fit,decorations.pathreplacing}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{maintheorem}{Theorem}

\theoremstyle{definition}

\theoremstyle{remark}

\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\Tor}{Tor}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\Frob}{Frob}

\DeclareMathOperator{\im}{im}

\newcommand{\Pol}{\mathcal P}

\newcommand{\C}{\mathbb C}

\newcommand{\N}{\mathbb N}

\newcommand{\HH}{\mathcal H}

\newcommand{\FI}{\mathrm{FI}}

\newcommand{\Res}{\operatorname{Res}}
\newcommand{\alt}{\bigwedge}
\hypersetup{pdftitle={Counterexamples to the higher trivariate diagonal harmonics conjecture and characters in all degrees},pdfauthor={Eren Ercan}}
\title[Characters of diagonal coinvariants]{Counterexamples to the higher trivariate diagonal harmonics conjecture and characters in all degrees}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{30 December 2026}
\microtypesetup{expansion=false}
\allowdisplaybreaks[2]
\begin{document}
\begin{abstract}
For every $n\ge20$ and all sufficiently large $m$, every irreducible multiplicity in higher trivariate diagonal harmonics exceeds the prediction of Bergeron and Pr\'eville-Ratelle. For every $n$ and any positive number of ordinary rows the eventual degree of each multiplicity is the dimension of the smoothable punctual locus. This holds also for nonresonant weights and added exterior rows. In three rows all leading growth for $n\ge20$ comes from partitions outside the Delta rectangle. The degree attains its upper bound $3n-4$ on both intervals $96\le n\le105$ and $132\le n\le150$, and is at least $2n+120$ for every $n\ge150$. We give a formula for every Schur multiplicity of diagonal coinvariants in any number of commuting and anticommuting alphabets. It uses Schur polynomials of products of matrices of order $n$ on $n$ labels. It includes every power of the alternating ideal, arbitrary weights on the moments, and a projector onto representatives. At fixed $n$ one rational series determines the multiplicities for all powers and row shapes. Through degree $n$ we prove Bergeron's quotient formula by deletion. We determine the first correction and the FI regularity $d+1$ in degree $d>0$. For independently weighted moments starting in order $b\ge2$ the sharp homology bound is $n+b-1$. We give applications to wreath products and Bergeron's second skew identity on row hooks.
\end{abstract}
\maketitle
\begingroup
\setcounter{tocdepth}{1}\small
\tableofcontents
\endgroup
\begin{center}\small
\begin{tabularx}{\linewidth}{@{}lX@{}}
\toprule
Result & Scope\\\midrule
Theorems~\ref{negative} and~\ref{degree} & Failure at every label and the growth of multiplicities in superspace.\\
Theorems~\ref{allrows} and~\ref{allpowers} & All multiplicities, including the shapes outside the Delta rectangle, and a finite stratification of the weights in all powers.\\
Corollaries~\ref{allfirst} and~\ref{tamari} & The first moment homology and the trivariate conjecture.\\
Theorem~\ref{main} & Bergeron's quotient of characters holds through degree $n$.\\
Theorem~\ref{reg} & The degree-$d$ functor has FI regularity $d+1$ for $d>0$.\\
Theorem~\ref{arbitrary} & Independent coefficients for any monomial list starting in order $b\ge2$, and nonresonant weights for the full list.\\
Theorem~\ref{sk} & Skewing agrees with the positive arms on row hooks for $n\ge d+2$.\\
\bottomrule
\end{tabularx}
\end{center}

\section{The higher trivariate conjecture}\label{growth}

Write $P$ for the polynomial ring on $a$ rows of $n$ labels, $\mathcal A$ for the ideal generated by alternating polynomials and $J$ for the ideal generated by the positive-degree invariants. Put
\[
 R^{(m)}=\sgn^{m-1}\otimes\mathcal A^{m-1}/J\mathcal A^{m-1}
                    \qquad(m\ge1).
\]
This is the module in \cite[(12)--(13)]{BPR12}. The orthogonal complement there represents the quotient, and the twist applies precisely for even $m$. In three rows Bergeron and Pr\'eville-Ratelle conjectured the character
\begin{equation}\label{pred}
 \sigma\longmapsto (-1)^{n-\ell(\rho)}(mn+1)^{\ell(\rho)-2}
                 \prod_{i\in\rho}\binom{(m+1)i}{i}
\end{equation}
for a permutation of cycle type $\rho$ \cite[Conjecture 2]{BPR12}. This is the character of the sign twist of the representation on labelled $m$-Tamari intervals by Bousquet-M\'elou, Chapuy and Pr\'eville-Ratelle \cite[Theorem 2]{BCP}. In particular its dimension is $(m+1)^n(mn+1)^{n-2}$.

\begin{maintheorem}\label{negative}
For every $n\ge20$, in three rows, the multiplicity of \emph{each} irreducible representation in $R^{(m)}$ exceeds its multiplicity in \eqref{pred} for all sufficiently large $m$. One sufficient bound is
\[
              m>(2n-1)!\,(2n)^n(n+1)^{n-2}.
\]
The multiplicities in $R^{(m)}$ are eventually polynomials of the same degree $D_n\ge2n-1$. More precisely,
\[
 D_n=3n-4\quad(96\le n\le105\ \text{or}\ 132\le n\le150),
 \quad D_n\ge
 \begin{cases}
 2n+84& (n\ge105),\\
 2n+120& (n\ge150).
 \end{cases}
\]
For any certified lower bound $2n-2<h\le D_n$ one may instead take
$m\ge 2n$ with $m^{h-2n+2}>e^{2n+1}h!/n^2$.
For each irreducible label the contribution from row shapes $\lambda_3\le m$ has order $m^{2n-2}$. The contribution from $\lambda_3>m$ has order $m^{D_n}$.
\end{maintheorem}

Thus both the dimension and the alternating multiplicity conjectures fail in higher powers. The first power $m=1$ remains open in general. For $n\le4$ the prediction holds for every $m$ by \cite[Theorem G(iv)]{H}. The cut at $\lambda_3=m$ is intrinsic. Precisely the shapes on the first side can be recovered from the rectangular Delta equations of \cite[Theorem G]{H}, as explained in Section~\ref{sec:allpowers}. This accounts for the different conclusions of the two character calculations.

\subsection{The degree of every multiplicity}

Let $Z_{n,a}$ be the reduced locus of smoothable length-$n$ schemes supported at the origin in $\mathbb A^a$. Smoothable means in the closure of the locus of distinct points in the Hilbert scheme. We assume $a\ge1$. Let $c_1,\ldots,c_n$ have all nonempty subsums nonzero and let $G\le S_n$ preserve $c$. Replace $J$ by $J_c$ generated by $\sum c_i h(X_i)$ for all polynomials $h$ without constant term, where $X_i$ is column $i$. We can also add finitely many odd rows, using the tensor signs for the polynomial algebra and the same definition of the ideals. Write $R^{(m)}(c)$ for the result.

\begin{maintheorem}\label{degree}
Put $D=\dim Z_{n,a}$. For every irreducible character $\chi$ of $G$ the multiplicity in $R^{(m)}(c)$, summed over the row degrees, is eventually polynomial of degree $D$, independently of the weights and the number of odd rows. For every $m\ge1$ it is at least
\[
                      \chi(1)\binom{m-1+D}{D}.
\]
\end{maintheorem}

\begin{proof}
First use ordinary rows. Form the Rees algebra
\[
 B=\bigoplus_{k\ge0}\mathcal A^k z^k\subset P[z],\qquad
 T=P^G[uz:u\text{ alternating}].
\]
Give $z$ the sign action. Thus $B^G=T$ by averaging coefficients, and $B$ is finite over $T$, generated by any set of generators of $P$ over $P^G$. One can use finitely many homogeneous alternants since $P$ is Noetherian. Any further alternant is a combination of these with symmetric coefficients by sign projection. Let $\mathfrak p=P^G_+$ and $F=T/\mathfrak p T$. This is standard graded by $k$. The module $B/J_cB$ is finite over the algebra generated over $\C$ by the $uz$, since $P/J_c$ is finite dimensional. Indeed interpolation at the distinct nonzero columns would give a vanishing subsum. The ideal $\mathfrak p$ acts nilpotently, so the support over $T$ lies over the origin.

We recall why $\operatorname{Proj}F$ has underlying reduced variety $Z_{n,a}$. Over distinct labelled points, the coordinates $uz$ record projective values of all alternants, that is, all determinants of monomial evaluations. The projective graph closure over $\operatorname{Spec} P^G$ is $\operatorname{Proj}T$ by the definition of the subalgebra in $P[z]$. On the chart where the determinant for a list $L$ of $n$ monomials is nonzero, the ratios replacing one column give the coordinates of every monomial in that basis. Multiplication by the variables therefore gives commuting matrices with cyclic vector the coordinate of $1$. These identities hold on the closure since they hold on distinct points. Conversely on a family of quotients with basis $L$ the ratios are the corresponding minors of the coordinate matrices. At the origin every limiting quotient is punctual, by the characteristic polynomials of the coordinates. Conversely any smoothing lifts after a finite base change to an ordered smoothing off the special fibre, and all ordered coordinates specialize to zero. Equivalently take the closure with ordered points, using finiteness over the symmetric power. This gives inverse maps on the reduced fibre. This graph description also explains the use of the principal component in \cite{EColl}.

Let $B_\chi=\Hom_G(\chi,B)$, writing the same symbol for a representation and its character. Over the fraction field of $T$ its dimension is $\chi(1)$. Indeed a nonzero $uz$ recovers $z$ over $\operatorname{Frac}P$, and the field extension with group $G$ has the regular representation by the normal basis theorem. Projection to the $\chi$-multiplicity space preserves the degree-zero generating property because all $uz$ are invariant. At the generic point of a component of $\operatorname{Spec}F$ of dimension $D+1$, its fibre has dimension at least $\chi(1)$ by Nakayama's lemma. The same holds after quotienting by $J_c$, since its generators belong to $\mathfrak p$. Choose that many independent degree-zero generators there. Choose $D+1$ degree-one coordinates algebraically independent on the component, possible since its coordinate ring is a standard graded domain. All degree-$k$ products in these coordinates times the chosen generators are linearly independent in the quotient. A relation would specialize to a dependence over the function field, forcing every coefficient polynomial to vanish. This gives the bound. Hilbert--Serre and the support bound give the polynomial and its degree.

Adding odd rows gives a split surjection to the ordinary quotient by setting the odd rows to zero. In the Rees algebra all further generators involving an odd variable belong to the nilpotent ideal of positive odd degree in the ambient polynomial algebra with $z$ adjoined. There are finitely many generators, so the enlarged algebra is finite over the ordinary Rees algebra. The ordinary moments still act by zero on the quotient. The same upper bound and eventual polynomiality follow.
\end{proof}

\subsection{The contribution determined by the Delta equations}

We prove the assertion about shapes for three ordinary rows, with the same weights and group as in Theorem~\ref{degree}. Throughout, order means upper and lower bounds by positive constants times the stated power for large $m$.

\begin{lemma}\label{almost}
The locus in $Z_{n,3}$ where the first two coordinates generate a subalgebra of dimension at least $n-1$ has dimension at most $2n-2$.
\end{lemma}
\begin{proof}
Write the coordinates as $x,y,w$. A punctual plane algebra of length $b$ varies in dimension at most $b-1$. Indeed fix the Jordan type of multiplication by $x$, with $s$ blocks, and let its centralizer algebra have dimension $u$. In that algebra the nilpotent elements form an irreducible variety of dimension $u-s$. The quotient by the radical is a product of matrix algebras of orders the multiplicities of the block sizes, and one takes the inverse image of the product of their nilpotent cones. This description follows also by writing maps between the modules $\C[x]/x^j$ and retaining the constant matrices at equal sizes. Choose $y$ in this variety and a cyclic vector in dimension $b$, then divide by the freely acting centralizer group. This gives at most $b-s$. If $x,y$ generate the whole length-$n$ algebra, $w$ is any element of the maximal ideal and the assertion follows.

Otherwise the plane subalgebra $A$ has length $b=n-1$ and the full algebra is $A\oplus\C w$. Multiplication by the maximal ideal of $A$ acts by zero modulo $A$. Thus $xw,yw\in\mathfrak m_A$, and $w^2\in A$ as well, by nilpotence modulo $\mathfrak m_A$ of the full algebra. Once $xw,yw$ are given, the two products $xw^2,yw^2$ are known, leaving at most $r=\dim\operatorname{soc}A$ parameters for $w^2$. These data determine the multiplication table. In embedding dimension two the equation $y(xw)=x(yw)$ leaves $2(b-1)-(b-3)=b+1$ parameters, since the image of the difference map is $\mathfrak m_A^2$. We have $s\ge r$ and $s\ge2$. If $s=r$, then $y$ kills $\ker x$. This is a proper closed condition in the irreducible nilpotent variety above. Indeed one may map a shortest block into another block by an injection and kill all other blocks. Hence in all cases the plane family has dimension at most $b-r-1$. Adding gives $2b$.

In embedding dimension one take a linear combination generating $A$ and use it as $x$, on either of the two open charts. Then $xw\in(x^2)$ by nilpotence on $(x)/(x^2)$, and $yw$ is determined. Together with $r=1$ and the plane bound this suffices. At $b=1$ the multiplication is fixed.
\end{proof}

Let $I$ in $T$ cut out the union of the components of $\operatorname{Spec} F$ of dimension greater than $2n-1$, using the unit ideal for an empty union. These components are invariant under $\GL_3$ since the group is connected. Every degree-one determinant of $w$-degree zero or one vanishes there by Lemma~\ref{almost}, since it needs at least $n-1$ independent plane columns. In $B/J_cB$ take the submodule killed locally by powers of $I$. It is killed by one power by finite generation. The quotient has no associated prime containing $I$. Indeed, if $I$ takes a lift into the torsion submodule, one higher power kills the lift. Its support thus has dimension at most $2n-1$, since every irreducible closed subset of larger dimension lies in the indicated union. The submodule is generated over the algebra of determinants by finitely many weight vectors. Hence in power degree $k$ its least $w$-degree is at least $2k-O(1)$, since only boundedly many factors of lower $w$-degree can occur. A row representation of shape $\lambda$ has least $w$-degree $\lambda_3$. Consequently every shape with $\lambda_3\le k+1$ contributes only to the quotient for large $k$, giving the upper bound by Hilbert--Serre.

For the lower bound use the family with basis $1,x,\ldots,x^{n-1}$, $x^n=0$, and $y,w$ arbitrary polynomials in $x$ without constant term. These quotients are smoothable by moving the roots of $x^n$. The basis determinant and its single replacements by $y$ or $w$ in the nonconstant slots give $2n-1$ algebraically independent coordinates on the cone, by taking ratios. Use the degree-zero generators of Theorem~\ref{degree} at the generic point of this family, choosing them homogeneous in $w$, of degrees at most $C$. Use $k-C$ factors from those coordinates and $C$ copies of the basis determinant. The resulting independent vectors all have $w$-degree at most $k$, giving the lower bound at every label.

\section{Collisions of points in three variables}\label{sec:collisions}

We give certificates for
\[
      D_n=\dim Z_{n,3}\ge 2n-1\quad(n\ge20).
\]
First consider $n=25$. Mix all twenty monomials of degree less than four with five independent quartics. On collapsing distinct points by scalar multiplication one obtains a length-$25$ quotient with these dimensions. The five-dimensional quotient of the fifteen quartics varies in dimension $50$, already greater than $48$. The smoothability assertion here follows from Douvropoulos, Jelisiejew, N\o dland and Teitler \cite[Proposition 5.3]{DJNT}. In particular the failure of \eqref{pred} in this rank follows without any of the calculations below. At nearby lengths we use two consecutive degrees and vary the points to first order during the collapse.

\subsection{A differential test}

Use points $Y=(Y_1,\ldots,Y_n)$ and the matrix $A$ of evaluations of all monomials up to degree $d+1$. Use a basis of columns $L$ consisting of all monomials below $d$, another $k$ of degree $d$ and $r$ of degree $d+1$. Write $C=A_L^{-1}A$, and let $U,V$ be the nonbasis columns in degrees $d,d+1$. Denote the last two groups of basis rows by $T,S$ in that order. Use the blocks
\[
       P=C_{T,U},\qquad Q=C_{S,V},\qquad E=C_{S,U}.
\]
With $r=0$ one may omit all columns of degree $d+1$.

\begin{lemma}\label{jets}
Suppose $E=0$ and the differential of $E$ in the point coordinates has rank $r|U|$. If the differential of $(E,P,Q)$ has rank $h$, then $D_n\ge h$. It suffices to check these conditions at distinct points over a prime field.
\end{lemma}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.98cm,y=.73cm,>=Latex,font=\small]
\definecolor{sea}{HTML}{195C78}
\definecolor{clay}{HTML}{9E421B}
\foreach \x in {0,7.7}{
  \draw[gray] (\x,0) rectangle +(4,3);
  \draw[gray] (\x,1) -- +(4,0) (\x,2) -- +(4,0) (\x+2,0) -- +(0,3);
  \node at (\x+1,3.35) {$U$}; \node at (\x+3,3.35) {$V$};
  \node[anchor=east] at (\x,2.5) {$<d$};
  \node[anchor=east] at (\x,1.5) {$d$};
  \node[anchor=east] at (\x,.5) {$d+1$};
  \node[sea] at (\x+1,1.5) {$P$}; \node[sea] at (\x+3,.5) {$Q$};
}
\foreach \x/\y in {1/2.5,3/2.5,3/1.5}{
 \node at (\x,\y) {$*$}; \node at (\x+7.7,\y) {$0$};}
\node[clay] at (1,.5) {$E=0$};
\node[clay] at (8.7,.5) {$dE_Y(H)$};
\draw[->,thick] (4.3,1.5) -- node[above] {$s(Y+sH)$} node[below] {$s\to0$} (6.3,1.5);
\end{tikzpicture}
\caption{A column of degree $d$ acquires a pole in a basis row of degree $d+1$. The rank condition removes the pole. Varying the velocity $H$ then fills that entire block of the limit.}
\end{figure}

\begin{proof}
Work on the open chart where $A_L$ is invertible. The equations $E=0$ cut out a smooth locus near the given point. In positive characteristic a nonzero maximal Jacobian minor makes this chart smooth over the localization of $\mathbb Z$ there. For example keep the complementary coordinates fixed and use multivariable Hensel lifting in the chosen minor. The nonzero minors, basis determinant and distinctness persist. This gives a point over $\mathbb Q_p$ on the locus of the equations and the nonvanishing minors, defined over $\mathbb Q$. That locus is therefore nonempty over $\overline{\mathbb Q}$ and over $\C$. Only lower bounds on the ranks are needed after lifting.

Collapse the points as $s(Y+sH)$. For a column of degree $e$ and basis row of degree $b$ the normalized coordinate becomes $s^{e-b}C_{ij}(Y+sH)$. The only possible poles occur in $E$, and this block now has limit $dE_Y(H)$. Columns of all higher degrees tend to zero. Thus the determinant chart gives a punctual limit, with blocks $P,Q$ and an arbitrary matrix in place of $E$. On the smooth locus the differential of $(P,Q)$ along $E=0$ has rank $h-r|U|$, by linear algebra. These values and the free block give image dimension at least $h$.
\end{proof}

\begin{center}\small
\begin{tabular}{@{}lrrrrl@{}}
\toprule
$n$ & $d$ & $k$ & $r$ & $r|U|$ & $h$ in order of $n$\\\midrule
20,21 & 3 & 7 & 3,4 & 9,12 & 39,41\\
22 & 3 & 8 & 4 & 8 & 44\\
23,24 & 3 & 9 & 4,5 & 4,5 & 45,49\\
25--28 & 4 & 5--8 & 0 & 0 & 50,54,56,56\\
29 & 4 & 8 & 1 & 7 & 62\\
30,31 & 4 & 9 & 1,2 & 6,12 & 62,66\\
32 & 4 & 10 & 2 & 10 & 65\\
33,34 & 4 & 11 & 2,3 & 8,12 & 65,70\\
35--39 & 4 & 12 & 3--7 & 9--21 & 72,80,86,90,92\\
40,41 & 5 & 5,6 & 0 & 0 & 80,90\\
96--105 & 7 & 12--21 & 0 & 0 & $3n-4$\\
132--150 & 8 & 12--30 & 0 & 0 & $3n-4$\\\bottomrule
\end{tabular}
\end{center}

The entries record ranks over prime fields. The accompanying file \path{jets.py} gives the points and integer row reduction. A second calculation in \path{transversality.py} restricts the differential to $\ker dE$ and checks a lift modulo $25$ when $r>0$. For $r>0$ the listed points are over $\mathbb F_5$, with each byte $25x+5y+w$. Otherwise start with $971$, iterate $u\mapsto16807u\bmod(2^{31}-1)$ and use the successive residues modulo $1000003$ as coordinates. In degree $e$ order monomials by increasing exponent of $x$ and then of $y$. Take the first independent columns in increasing degree. This checks $E=0$ by the pivot positions. For a variation $v$ of the $i$th point, the column of the differential to use is the indicated part of
\[
             (A_L^{-1})_{*,i}
        \big(\partial_v A_{i,*}-(\partial_v A_{i,L})C\big).
\]
Row reduction gives the two ranks in the table. For $96\le n\le105$ the homogeneous divisors and their dimensions were obtained in \cite[Theorem 6.1 and Section 13.3]{EColl}. We use that interval also for an extension by a moving curve. The independent row reduction in \path{shells.py} checks both intervals in the last two rows and the two projected ranks below, using the same integer recurrence. The dimension cannot exceed $3n-4$, since removing the three means leaves an irreducible smoothable component of dimension $3n-3$ with the punctual locus a proper closed subset.

\subsection{All greater lengths}

At $41$ the dimension $90$ fills $\operatorname{Gr}(6,21)$, as also follows from \cite{DJNT}. Write $S_j$ for ternary forms of degree $j$. In the dual polynomial space take the span of the duals through degree four and any six-dimensional $W\subset S_5^*$. This describes a smoothable scheme by its annihilator. For $b\ge1$ adjoin the coefficient functionals of orders $5,\ldots,4+b$ of the substitution
\[
       (x,y,w)=\left(t,\sum_{i=1}^b a_i t^i,
                             \sum_{i=1}^b b_i t^i\right).
\]
Require that evaluation $v$ at $(1,a_1,b_1)$ in degree five lies outside $W$. This gives a smoothable scheme of length $41+b$. Indeed adjoin $b$ distinct points of the curve away from the origin to the first scheme. Modulo its dual space the first $b$ independent coefficients start at degree five, since their highest homogeneous terms are evaluations in successive degrees. Choosing parameters $t=s,2s,\ldots,bs$ and inverting the Vandermonde matrix gives the stated span in the limit. A disjoint union with reduced points preserves smoothability.

To count the parameters, choose a general seven-plane $W'$ containing $v$, and take any six-plane complement to $v$ in it. The resulting space depends only on $W'$ and the displayed curve coefficients. Its intersection with the degree-five dual is $W'$. For fixed $v$ these choices have dimension $6(20-6)=84$. A general such plane meets the degree-five Veronese surface only at $v$, with no tangent direction there. Indeed requiring another specified point or tangent direction costs $14$ dimensions and the choices have dimension at most two. This recovers $a_1,b_1$. For $i\ge2$ read the coefficient functional of order $4+i$ modulo the earlier ones, normalizing its highest term by $x^{4+i}$. Its terms in degrees above five are already fixed by the preceding parameters. Hence its degree-five part is determined modulo $W'$, since any combination of earlier terms of orders greater than five has a nonzero highest part unless all its coefficients vanish. The new entries are $a_i,b_i$ times the two tangent directions of the Veronese surface, independent modulo $W'$. This recovers the remaining parameters successively. Thus
\[
                 D_{41+b}\ge84+2b>2(41+b)-2 .
\]

\subsection{Keeping the direction of the attached curve}

To obtain the stronger uniform bounds we need the freedom remaining
after adjoining one evaluation vector. For $(d,k)=(7,21),(8,30)$ set
$n_0=\binom{d+2}3+k$, respectively $105,150$, and put
$H=\binom{d+2}2$. Use the homogeneous collapse of Lemma~\ref{jets}.
Its top dual space $W\subset S_d^*$ has row matrix $[I_k\mid P]$
in the chart of that lemma. For a fixed evaluation $v$ at $(1,0,0)$,
project to $S_d^*/\langle v\rangle$. We claim that the projected
$k$-planes fill a dense open subset of the target Grassmannian.

In the quotient by $W$, the evaluation is the row
$R=v_U-v_TP$. Choose its first nonzero entry $R_p$. For each
variation $\dot P$ the projected tangent map is represented, up to
common nonzero scale, by
\[
     (R_p\dot P_{ij}-R_j\dot P_{ip})_{i\in T,\ j\in U\setminus\{p\}}.
\]
Indeed the differential before projection takes values in
$\operatorname{Hom}(W,S_d^*/W)$, and projection on the target
divides further by the line of $R$. With the points and prime
specified above, the two ranks are $294=21(36-21-1)$ and
$420=30(45-30-1)$. These are full ranks. The nonzero minors lift
to characteristic zero on the open configuration chart. Dominance
and constructibility prove the claim. A linear change of variables
permits any evaluation direction.

Now take the curve of the preceding construction with $b\ge1$.
The resulting $(k+1)$-plane $W'=W+\langle v\rangle$ is general
among the planes containing its first evaluation. This time the
number of parameters for fixed $v$ is $k(H-k-1)$. A second
Veronese point or a prescribed tangent direction costs $H-k-1$
conditions, greater than two in both cases. The recovery argument
above, with degree $d$ in place of five, recovers the two coefficients
at each of the $b$ orders. The lower degrees through $d-1$ already
belong to the dual space. This proves
\[
 D_{105+b}\ge294+2b,\qquad D_{150+b}\ge420+2b.
\]
At $b=0$ the last two rows of the table suffice.

\begin{proof}[Proof of Theorem~\ref{negative}]
Combine the dimension estimates with Theorem~\ref{degree} and the estimate for the two ranges of row shapes. In \eqref{pred} the absolute value at every permutation is at most $(2n)^n(n+1)^{n-2}m^{2n-2}$. In the scalar product with $\chi$ this bound increases by at most the factor $\chi(1)$. The lower bound for the multiplicity is at least $\chi(1)m^{2n-1}/(2n-1)!$. This proves the assertion.

For the refined threshold average the absolute character bound over
cycle types before comparing. Put $x=mn+1$. Since
$\binom{(m+1)i}{i}\le(e(m+1))^i$ and the cycle enumerator is
$x(x+1)\cdots(x+n-1)$, the predicted multiplicity divided by
$\chi(1)$ is at most
\[
 \frac{(e(m+1))^n x(x+1)\cdots(x+n-1)}{x^2 n!}
 \le \frac{e^{2n+1}m^{2n-2}}{n^2}\qquad(m\ge2n).
\]
Here $x+n-1=n(m+1)$ and $(1+1/m)^{2n}\le e$.
The true quotient by $\chi(1)$ is at least $m^h/h!$.
\end{proof}

\section{Bergeron's formula}

We turn to the character with its row degrees retained. Sections~\ref{sec:allrows} and~\ref{sec:allpowers} give a formula without a degree bound. We first establish a simpler expression in the range of Bergeron's conjecture.

Let $V$ be a complex vector space of rows with alphabet $X$. For a finite set $A$ of labels put
\[
 P_A=\Sym(V\otimes\C^A),\qquad R_A=P_A/(P_A^{S_A})_+P_A .
\]
The space $\HH_A$ of diagonal harmonics is the joint kernel of the positive invariant differential operators with constant coefficients. It pairs perfectly with $R_A$. We give the differential dual the same polynomial weights. Write $\lambda$ for a row partition and $\mu$ for a symmetric-group label. We use $n$ for $A=[n]$, write $Z$ for the label alphabet and put $\Omega[X]=\sum_{i\ge0}h_i[X]$. Congruences through a degree refer to total degree in $X$.

\begin{maintheorem}\label{main}
For all $n\ge1$, through degree $n$,
\begin{equation}\label{eq33}
          \Frob\HH_n(X;Z)=\frac{h_n[Z\Omega[X]]}{h_n[\Omega[X]]}.
\end{equation}
Multiplication $P_n^{S_n}\otimes\HH_n\to P_n$ is an isomorphism in these degrees. In degree $n+1$, for $n\ge2$, the difference of the left and right sides of \eqref{eq33} is Schur positive in both alphabets. Its coefficient at $s_{(n,1)}[X]$ is precisely $s_{(n-1,1)}[Z]$.
\end{maintheorem}

Bergeron proposed \eqref{eq33} with the bound $n$ in \cite[Section 4, (33)]{B13}. In \cite[Theorem B]{E} we proved it in degree $d\le n$ for $n\ge 2d-7$ or $d\le8$, and for all $d\le n$ on the row types of length at most two or second part at most two \cite[Theorems 11.7 and 12.7]{E}. Here we prove the full assertion directly.

Gonz\'alez and Manosalva \cite[Theorems 1.1, 6.1 and 7.1]{GM} use the presentation and character range of \cite[Theorems 12.10 and 14.5]{E} to give explicit bases through $\lfloor n/2\rfloor+2$. Their projection identifies the first relation space at each label. The deletion argument for the full list also appears in \cite[Lemma 6.10]{H}. Here we give the weighted sublist theorem and the homological bounds. For a character calculation in arbitrary degree, Sections~\ref{sec:allrows} and~\ref{sec:allpowers} use only the definitions above and the homology bound for Corollary~\ref{allfirst}.
For a nonconstant monomial $f$ in one column put $p_f=\sum_{i\in A} f(X_i)$, where $X_i$ denotes column $i$. Let $K(A)$ be the homological Koszul complex on all $p_f$ over $P_A$. Give the exterior generator for $p_f$ internal degree $\deg f$. In each internal degree the complex is finite. Its zeroth homology is $R_A$ by expansion of products of power sums. An injection of label sets includes harmonics by leaving the polynomial unchanged. We use the resulting FI module $\HH^{(d)}$ of harmonics in degree $d$, with
\[
 t_r(F)=\sup\{N:H_r^{\FI}(F)_N\ne0\},\qquad
 \operatorname{reg}F=\sup_{r\ge0}\big(t_r(F)-r\big).
\]

\begin{maintheorem}\label{reg}
In any positive row dimension,
\begin{align}
 (H_jK([n]))_d &=0 &&(j>0,\ d<n+j),\label{moment}\\
 t_r(\HH^{(d)})&=d+r+1 &&(r\ge0,\ d>0).\label{regular}
\end{align}
In particular $\operatorname{reg}\HH^{(d)}=d+1$.
\end{maintheorem}

Thus every degree-$d$ harmonic on $d+2$ or more labels is a sum of harmonics each omitting one label. On $d+3$ or more labels all relations among these summands follow from omitting two labels. The upper bound here is independent of both the number of rows and the symmetric-group label. Section~\ref{sksec} applies it to Bergeron's hook modules. Section~\ref{wreath} gives the character formula for wreath products and the first correction for their monomial subgroups.

\section{Moment homology and deletion}

We prove the upper bounds together. For $d\ge0$ let $E(d)$ be the assertion that $K(A)$ has no positive homology in internal degrees $e\le d$ when $|A|\ge e$. We allow $A=\varnothing$ in degree zero. The assertion $E(0)$ is immediate.

\begin{lemma}\label{free}
Assume $E(d)$. Let $A,B$ be disjoint and $e\le\min(d,|A|)$. Choose homogeneous equivariant lifts of $R_A$ in $P_A$. Then multiplication gives
\[
                   P_B\otimes R_A \longrightarrow R_{A\sqcup B}
\]
as an isomorphism through degree $e$, respecting multiplication by the variables of $B$ in this range.
\end{lemma}
\begin{proof}
Filter $K(A\sqcup B)$ by powers of the ideal of the columns in $B$, giving the exterior generators filtration zero. The associated graded differential uses just $p_f(A)$, since $p_f(B)$ has positive filtration. Its homology through internal degree $e$ is $P_B\otimes R_A$ in homological degree zero by $E(d)$. The spectral sequence degenerates there and the multiplication map induces the identity on the associated graded.
\end{proof}

\begin{lemma}\label{move}
Under $E(d)$, we have $(H_jK(A))_d=0$ for $j>0$ and $|A|+j\ge d+1$.
\end{lemma}
\begin{proof}
If $j>d$ the chain term vanishes. Otherwise adjoin a set $B$ of $j$ labels. Take the double Koszul complex on the moments of $A\sqcup B$ and the coordinates of $B$. Taking coordinate homology first sets the new columns equal to zero, leaving $K(A)$. Taking moment homology first leaves only the coordinate complex on $R_{A\sqcup B}$ in the required degrees.

\begin{figure}[ht]
\centering
\definecolor{ink}{HTML}{285F7D}
\definecolor{rust}{HTML}{995023}
\begin{tikzpicture}[x=1cm,y=1cm,>=Latex,font=\small]
\node at (0,2.05) {Koszul index};
\node at (0,1.28) {Polynomial degree};
\node at (0,.48) {Coefficient space};
\foreach \i/\k/\e in {3.2/{j+1}/{d-j-1},7.2/{j}/{d-j},11.2/{j-1}/{d-j+1}}{
 \node at (\i,2.05) {$\k$};
 \node[ink] at (\i,1.28) {$\e$};
 \node[draw=ink,fill=ink!6,minimum height=.62cm,minimum width=2.2cm] at (\i,.48) {$(P_B\otimes R_A)_{\e}$};
}
\draw[->,ink] (4.58,.48)--(5.82,.48);
\draw[->,ink] (8.58,.48)--(9.82,.48);
\draw[rust,thick] (9.82,.02)--(12.58,.02);
\node[rust,below] at (11.2,-.03) {last degree needed};
\end{tikzpicture}
\caption{After adjoining $j$ labels, exactness at the middle term uses the polynomial description only up to $d-j+1$. Each box is tensored with the exterior power of the coordinate space in the top line. A negative degree gives zero.}
\label{fig}
\end{figure}

For homology at index $j$ the largest polynomial degree needed is $d-j+1$ in the outgoing term (Figure~\ref{fig}). Since $|A|\ge d-j+1$, Lemma~\ref{free} identifies these three terms and their maps with the coordinate complex on $P_B$ tensored with $R_A$. This complex is exact in every positive index.
\end{proof}

\begin{lemma}\label{fi}
Under $E(d)$, $H_r^{\FI}(\HH^{(d)})_N=0$ for $N\ge d+r+2$.
\end{lemma}
\begin{proof}
For $|A|=N$ the FI complex of $F$ has terms
\[
 C_r(F)_A=\bigoplus_{\substack{I\subseteq A\\|I|=r}}
                 \det(\C^I)\otimes F(A\setminus I).
\]
The differential is the alternating sum of inclusions obtained by restoring one label \cite{CE}. For the polynomial functor $P$ in degree at most $d$, this complex is exact when $N>d$. Each monomial gives the augmented simplex on the nonempty set of its unused labels.

Apply this construction to the degree-$d$ differential dual of $K$. It is covariant on injections since setting columns to zero preserves the power sums. Each term is a polynomial space with a fixed exterior factor independent of the label set. Taking FI homology first therefore gives zero for $N>d$.

In the other order write $(r,j)$ for FI index $r$ and moment cohomological index $j$ after duality. The total homological index is $r-j$. At $(r,0)$ the second page is $H_r^{\FI}(\HH^{(d)})_N$. No higher differential leaves this position. The only possible incoming differentials start at
\[
                   (r+j+1,j),\qquad j\ge1.
\]
Their first-page terms use $H_jK$ on $N-r-j-1$ labels. If $N\ge d+r+2$, Lemma~\ref{move} kills every such term. The limit is zero, so the second-page entry was already zero.
\end{proof}

\subsection{The induction step}

\begin{proposition}\label{fresh}
Assume $E(d)$ and let $n\ge d+1$. In degree $d$ the map
\begin{equation}\label{ev}
 \Sym(V)\otimes R_n\longrightarrow\bigoplus_{i=1}^n R_n,\qquad
                      f\otimes h\longmapsto (f(X_i)h)_i
\end{equation}
is injective. Consequently $E(d+1)$ holds.
\end{proposition}
\begin{proof}
Write a kernel vector as a polynomial $\sum_\alpha w^\alpha h_\alpha$ in a new column $w$, with $h_\alpha\in (R_n)_{d-|\alpha|}$. Its value at every $X_i$ is zero. Summing gives $n h_0=0$, since all positive power sums vanish in $R_n$. This removes the one coefficient whose degree could be too large for deletion.

Suppose a term remains and take the least $s=|\alpha|$ with $h_\alpha\ne0$. Thus $s\ge1$. In the $i$th evaluation reduce modulo $(X_i)^{s+1}$. Lemma~\ref{free}, with $B=\{i\}$ and $n-1\ge d$, identifies the component of column degree $s$ with
\[
         \sum_{|\alpha|=s} w^\alpha\otimes
                        h_\alpha\big|_{X_i=0}
           \quad\text{in }\Sym^s V\otimes(R_{[n]\setminus i})_{d-s}.
\]
Indeed the lifts in the lemma identify the column ideal filtration with ordinary degree in $w$ through degree $d$. All the displayed restrictions vanish. But
\[
                         n\ge d+1\ge (d-s)+2 .
\]
Lemma~\ref{fi} at index zero in degree $d-s$, dualized, says precisely that these restrictions together are injective. This is a contradiction.

Now take the part linear in a fresh row $z$ of the moment complex in degree $d+1$. A factor of $z$ can occur either in a polynomial coefficient or in one exterior generator for a moment $\sum_i z_i f(X_i)$, including $f=1$. Taking homology first on all moments without $z$, we are left by $E(d)$ with two terms, in homological degrees one and zero. They are precisely \eqref{ev} in degree $d$. Hence this part has no positive homology.

Every nonempty Schur functor has a nonzero part linear in a fresh row, by the one-box branching rule in sufficiently many rows. The complexes are homogeneous polynomial functors of the row space and taking the indicated part is exact. Thus positive homology in degree $d+1$ vanishes in every row dimension at every $n\ge d+1$.
\end{proof}

\subsection{Sharpness of regularity}

The induction and Lemmas~\ref{move} and~\ref{fi} prove \eqref{moment} and the upper bound in \eqref{regular}. We recall the one-row calculation for the reverse inequality and for use in the first omitted degree.

\begin{lemma}\label{edge}
For one row and $N=d+r+1$ with $d>0$, the degree-$d$ FI homology at index $r$ on $N$ labels is $\alt^{r+1}\mathrm{Std}_N$, where $\mathrm{Std}_N$ is the reflection representation.
\end{lemma}
\begin{proof}
Over $\C[x_1,\ldots,x_N]$ put
\[
 A^i=\bigoplus_{|I|=i}\theta_I\,\C[x_j:j\notin I],\qquad
 B^i=\im(A^i\to A^{i+1}).
\]
The map wedges with $\sum_j\theta_j$ and sets each new omitted coordinate to zero. On each monomial this is exterior multiplication on its missing indices. It is exact in positive degrees. Thus $0\to B^r\to A^{r+1}\to B^{r+1}\to0$ is exact and $B^0=A^0/(e_N)$. Backwards induction using the depth lemma gives that $B^i$ is Cohen--Macaulay of dimension $N-i-1$ for $0\le i<N$, starting with $B^{N-1}=A^N$. Indeed $B^i$ is supported on the coordinate $(N-i-1)$-planes, and the depth bound gives the reverse inequality for dimension.

The elementary functions through the indicated dimension are parameters by restriction to each plane, and the higher ones annihilate the module. Reduce the short exact sequence by the common regular sequence $e_1,\ldots,e_{d-1}$. Multiplication by $e_d$ is now injective on the first two terms and zero on the third. The connecting map identifies the kernel of the first arrow after reduction by $e_d$ with the third term shifted up by $d$. This kernel is the dual FI homology, since the reduced $B^r$ is the cokernel of the preceding arrow by right exactness. Its degree-$d$ part is therefore the constant term of $B^{r+1}$. This is exterior multiplication by the invariant vector on $\alt^{r+1}\C^N$, with image isomorphic to $\alt^{r+1}\mathrm{Std}_N$. This representation is self-dual.
\end{proof}

The one-row summand splits off by projection to a single row in every positive row dimension. This finishes the proof of Theorem~\ref{reg}.

\section{Independent coefficients and missing low orders}\label{weights}

Take a collection $\mathcal A$ of distinct monomials of degrees at least $b\ge2$ in a column, and set
\[
             p_f=\sum_{i=1}^n c_{fi} f(X_i),\qquad f\in\mathcal A .
\]
The coefficients may vary independently over $\C^*$. Write $K_c$ for the Koszul complex and $R_c$ for the quotient. The following bound does not depend on how many orders or individual monomials have been omitted.

\begin{theorem}\label{arbitrary}
For $j>0$,
\[
       (H_j K_c)_D=0\qquad(D<n+b-1+j).
\]
Through degree $n+b-1$ the quotient is locally free over the Laurent polynomial ring of parameters and commutes with arbitrary base change. Its multigraded series is the truncation of
\[
      \prod_{x\in X}(1-x)^{-n}\prod_{f\in\mathcal A}(1-\mathrm{wt}(f)).
\]
The bound for $j=1$ is sharp for every $n,b$. The same vanishing with $b=1$ holds for the complete list of positive monomials if $c_{fi}=c_i$ and every nonempty subset of the $c_i$ has nonzero sum.
\end{theorem}

\begin{proof}
We first use multilinear degrees on any finite set of rows, allowing an arbitrary subcollection of the subsets of size at least $b$ and independent coefficients on their moments. The total degree is the number of rows used. Work on all subsets of a given label set, restricting the coefficients. When adjoining labels we may extend the list with any nonzero coefficients. The deletion complex here is a complex on subsets. No symmetry of the parameters is needed.

Put $c=b-1$. Induct on $D$ for the assertion of vanishing in positive indices when $D\le n+c$, including $n=0$. In completed degrees $e<D$ the filtration of Lemma~\ref{free} separates new columns through degree $|A|+c$. The double complex of Lemma~\ref{move} gives vanishing at index $j>0$ if $e\le |A|+c+j-1$. These arguments work in each multilinear degree since every multidegree encountered is a subdegree. The deletion proof of Lemma~\ref{fi} now gives vanishing in index $i$ on $N$ labels provided
\[
               N>e,\qquad N\ge e+i+2-c .
\]
Indeed the possible incoming term at index $j$ uses $N-i-j-1$ labels and the preceding bound. In particular simultaneous restriction to all one-label deletions is injective for $N>e$.

Take any of the $D$ rows as last. The two-term test of Proposition~\ref{fresh} has at label $i$ the expression
\[
              \sum_T c_{T\cup\{D\},i} X_{T,i}h_T ,
       \qquad X_{T,i}=\prod_{u\in T} X_{ui},
\]
with $T$ ranging over the allowed sets after removing the last row. A least nonzero coefficient has $s=|T|\ge b-1$. Separating column $i$ through degree $D-1\le n-1+c$ shows that each such coefficient vanishes on deleting $i$, since the $X_{T,i}$ are independent and their scalar weights are units. Its degree $D-1-s$ is at most $n-1$, so deletion gives a contradiction. This proves the induction. The double complex gives the stated range in all indices.

For repeated variables split each row into separate copies. Use every subset with an allowed multiplicity vector and give it the coefficient of the associated monomial. Taking invariants under permutations of the copies recovers the original complex in that multidegree. Indeed polarize each factor and distribute the copies, averaging over their permutations. Identification of copies inverts this operation on orbit sums after normalization. Repeated identical exterior generators have zero average. This proves the assertion for any list. In the last assertion of the theorem take $c=0$. The constant coefficient in the test disappears on summing over $i$ since the other terms are weighted moments and $\sum c_i\ne0$. The remaining coefficients have degree at most $n-2$, as required for deletion. The same reasoning works on each nonempty subset and new weights can be chosen avoiding finitely many hyperplanes.

The Euler characteristic gives the series. In each degree the complexes are finite and fibrewise acyclic in positive indices. Starting on the left, a maximal nonzero minor splits each differential locally on its constant-rank locus, giving the assertion over the parameter ring. For sharpness take one row, all coefficients one and all powers from $b$ on. The recurrence with characteristic polynomial $\prod_i(T-X_i)$ expresses $p_{n+b}$ in terms of the preceding $n$ moments. The coefficient one on its Koszul generator excludes a boundary.
\end{proof}

\begin{corollary}\label{infweight}
On $n$ labels omit the linear moments and impose all higher moments with coefficients one. Through degree $n+1$ the character in arbitrary commuting and exterior alphabets is the restriction from $n+1$ labels of the ordinary moment quotient. In degree $n+2$ their difference is precisely the difference of the first homology characters, with the second restricted in the same way.
\end{corollary}
\begin{proof}
The Euler series agree in all degrees. The extra polynomial column cancels the linear exterior generators, also equivariantly for the subgroup fixing the column. Only first homology can intervene at degree $n+2$. Signed multilinearization gives exterior rows.
\end{proof}

\section{The character and its first correction}

Put $U_n=\C^n$ with the permutation action. The graded Euler character of the moment complex is
\[
 E_n(V)=
 \big[\Sym(V\otimes U_n)\big]\,
 \sum_{j\ge0}(-1)^j\big[\alt^j(\Sym^{>0}V)\big].
\]
Multiplication here means tensor product with diagonal action. The exterior sum is the reciprocal of the character of the polynomial algebra on the formal moments. Through degree $n$ the formal moments generate freely. Indeed the expansion of a product of power sums begins with the orbit sum on distinct indices times a nonzero integer. All other terms use fewer indices, and each list in these degrees has length at most $n$.

The polynomial ring has Frobenius series $h_n[Z\Omega[X]]$, by taking the tensor power of the polynomial algebra in one column. Its invariants have character $h_n[\Omega[X]]$. Formula~\eqref{eq33} now follows from \eqref{moment}. Multiplication from invariants times harmonics is surjective by graded induction since the harmonics give a section of the coinvariant quotient. Equality of characters proves injectivity through degree $n$.

\begin{corollary}\label{polys}
If $\sigma\in S_n$ has $c_i$ cycles of length $i$, its graded trace on diagonal harmonics in $k$ rows through total degree $n$ is
\[
 \prod_{i\ge1}\prod_{a=1}^k(1-x_a^i)^{-c_i}
 \prod_{0\ne\alpha\in\N^k}(1-X^\alpha).
\]
In particular at the identity the dimension series by total degree is
\[
          (1-z)^{-kn}\prod_{j\ge1}(1-z^j)^{\binom{k+j-1}{j}}
                       \pmod {z^{n+1}} .
\]
For commuting rows $X$ and anticommuting rows $Y$ the Frobenius formula holds with $p_i[X]$ replaced by $p_i[X]+(-1)^{i-1}p_i[Y]$ throughout.
\end{corollary}
\begin{proof}
Take traces in the Euler character. For the last assertion, signed evaluation on multilinear components is exact over $\C$ and carries the moment quotient to the superspace coinvariant quotient. The power sums still generate by expansion on distinct labels, now with the signs of the interchanges.
\end{proof}

This gives the character and dimension polynomials asked for by Church, Ellenberg and Farb \cite[Problems 1.10 and 1.12]{CEF} throughout the range proposed by Bergeron.

\subsection{The first omitted degree}

Let $L_n=(H_1K([n]))_{n+1}$. By \eqref{moment} this is the only positive homology in its degree. The formal moment algebra overcounts the invariants here by $\Sym^{n+1}V$. Indeed the missing lists on distinct labels have length $n+1$ and all entries are linear. Taking the reciprocal of the invariant character therefore gives
\[
 \left[\Frob\HH_n-\frac{h_n[Z\Omega[X]]}{h_n[\Omega[X]]}\right]_{n+1}
             =\Frob L_n-s_{n+1}[X]s_n[Z].
\]
On one row the first $n$ power sums are a regular sequence and the next one is redundant. Thus row $(n+1)$ in $L_n$ consists of one trivial representation. This proves the positivity in Theorem~\ref{main}.

To find row $(n,1)$ take the component of bidegree $(n,1)$. By the same two-term calculation as in Proposition~\ref{fresh} we must find the kernel of evaluation of
\[
                   F(w)=\sum_{s=0}^n w^s h_s
\]
at the $n$ roots in the ordinary one-row coinvariant ring $C_n$, with $\deg h_s=n-s$. Again $h_0=0$. The ring $C_n$ is free over $\C[x_i]/x_i^n$ and reduces to $C_{n-1}$ modulo $x_i$, by the ordinary coinvariant basis. If the least nonzero $s$ lies between $1$ and $n-1$, the same restriction argument forces $s=1$ by Lemma~\ref{fi}. In that case $h_1$ belongs to the dual of the zeroth FI homology in degree $n-1$, which is $\mathrm{Std}_n$ by Lemma~\ref{edge}.

Every such coefficient occurs. For each $j$ take
\[
                        F_j(w)=w h_{n-1}(w,x_j),
\]
where $h_{n-1}$ now denotes the complete symmetric function. At $w=x_i$ with $i\ne j$ this vanishes by inverting the elementary series on the other $n-2$ roots. At $i=j$ it is $n x_j^n=0$. The linear coefficients $x_j^{n-1}$ are nonzero and sum to zero, hence span the standard representation. The kernel with zero linear coefficient is spanned by $w^n$. Subtracting the contribution of the one-row shape gives precisely the asserted coefficient at $(n,1)$. This finishes Theorem~\ref{main}.

\subsection{Minimal relations}

There is an intrinsic module for the whole correction in degree $n+1$. Put $A_+=\Sym^{>0}V$ and use $\C$ for the residue field at the origin of $P_n$. Internal degree counts polynomial variables, so the generators in $\Sym^i V\subset A_+$ have degree $i$.

\begin{theorem}\label{betti}
For all $j\ge1$ the natural map
\[
          \alt^j A_+\longrightarrow\Tor^{P_n}_j(R_n,\C)
\]
is an isomorphism through internal degree $n+j-2$, and is injective in degree $n+j-1$. For $j=2$ its cokernel in degree $n+1$ has Frobenius character
\[
             \left[\Frob\HH_n-\frac{h_n[Z\Omega[X]]}{h_n[\Omega[X]]}\right]_{n+1}.
\]
Thus the first error in Bergeron's quotient counts the additional minimal relations among the invariant generators. On row $(n,1)$ these form one standard representation for every $n\ge2$.
\end{theorem}
\begin{proof}
Let $C$ be the mapping cone of the augmentation $K([n])\to R_n$. Its homology vanishes in indices zero and one, and for $i\ge2$ it is $H_{i-1}K([n])$, supported from degree $n+i-1$ by Theorem~\ref{reg}. After derived tensor product over $P_n$ with $\C$ the same lower bounds hold. Indeed taking the coordinate Koszul complex adds at least $a$ degrees in index $a$. The source $K([n])$ becomes $\alt^\bullet A_+$ with zero differential. The long exact sequence proves the range.

In degree $n+1$ and index two the tensor product of the cone gives $L_n$. No incoming differential in the homology spectral sequence can meet it, since indices below two vanish before taking coordinate homology. The remaining exact sequence in this degree is
\[
 0\to\alt^2 A_+\to \Tor^{P_n}_2(R_n,\C)\to L_n
             \longrightarrow \Sym^{n+1}V\to0 .
\]
Here $\Tor^{P_n}_1(R_n,\C)_{n+1}=0$. Indeed the power sums of orders at most $n$ generate the invariant algebra, by polarizing Newton's identities applied to a linear combination of the rows. This proves the character assertion.
\end{proof}

\subsection{Varying the moments}

Write $T=n^{-1}\sum_i X_i$ for the column of means and $Y_i=X_i-T$. For each monomial $f$ of degree at least two replace $\sum_i f(Y_i)$ by
\[
                         \sum_i f(Y_i)+g_f(T,Y)
\]
where $g_f$ is homogeneous of the same degree, belongs to the ideal $(T)$ and is invariant under permutations of the labels. Keep the coordinates of $T$ free. Coefficients may belong to any commutative $\C$-algebra $B$.

\begin{corollary}\label{deform}
Through degree $n$, the quotient by these modified moments is free over $B$ and its formation commutes with every base change. Its associated graded for the $(T)$-adic filtration in those degrees is
\[
             B\otimes\Sym(V)\otimes R_n ,
\]
where the middle factor records the filtration. Its label character is the restriction from $R_{n+1}$. For row-equivariant changes the statement holds with the full row action as well.
\end{corollary}
\begin{proof}
The associated graded Koszul differential uses only the moments of the centred variables. Their complex on $\sum Y_i=0$ is obtained by resolving the independent linear moments first. Theorem~\ref{reg} now gives the asserted graded pieces as in Lemma~\ref{free}. They are free, so the finite filtration in each degree splits over $B$. The restriction assertion follows from Lemma~\ref{free} with one new label. This removes the extra restrictions on the rows and rank within $d\le n$ in the moment deformation of \cite[Theorem 6.9]{H}.
\end{proof}

\section{Bergeron's second skew identity}\label{sksec}
Let $\Pol_n\subseteq\HH_n$ be generated from the Vandermonde $\Delta_n=\det[x_i^j]_{0\le j<n}$ under partial derivatives and polarizations $\sum_i X_{vi}\partial_i^\alpha$ with $|\alpha|>0$. Here $X_i$ is the $i$th column and $x$ is a first row. Let $M_a$ be generated in the same way after replacing the column of exponent $a$ by inert variables $\theta_i$. Write $M_n=0$ and $S_a=M_a/M_{a+1}$. Skewing a polynomial character by $e_1^\perp$ takes the part linear in one further row.

\begin{maintheorem}\label{sk}
Let $d>0$ and $n\ge d+2$. On every row partition $(d-b,1^b)$, $0\le b<d$, we have
\[
     e_1^\perp[S_0]=[M_1]=\sum_{a=1}^{n-1}[S_a]=e_1^\perp[\HH_n]
\]
in degree $d$. The skew is taken before extracting the row partition. Furthermore $[M_1]=e_1^\perp[\HH_n]$ holds on every row $\lambda$ of degree $d$ with $\lambda_3\le1$. It holds on all rows if $n\ge\max(d+2,2d-3)$.
\end{maintheorem}

The equality of the first two characters is Bergeron's second skew identity \cite[Conjecture 1.3, (20)]{B}. The hook condition here is on the row alphabet. The case where the symmetric-group label is a hook was proved in \cite[Section 8]{Old}. The two-row identity in all degrees is \cite[Theorem A]{Q}. For general row shapes \cite[Theorem A]{S} proves the identity for $n\ge2d-1$ and at each $\mu$ through degree $\mu_1$.

\begin{corollary}\label{cycle}
Let $N-r\ge d+2$ and $r\ge1$. On row types with $\lambda_3\le1$, every cycle in $C_r(\HH)_N$ in degree $d$ is generated under ordinary derivatives and polarizations by
\[
 \Omega_{N,r}=\sum_{|I|=r}(-1)^{\sum_{h=1}^r(i_h-h)}
                        \theta_I\,\Delta_{[N]\setminus I},
 \qquad I=\{i_1<\cdots<i_r\},
\]
where $\theta_I$ is the oriented basis vector of $\det(\C^I)$ for the increasing order. For arbitrary rows the same holds if $N-r\ge\max(d+2,2d-3)$.
\end{corollary}
\begin{proof}
The displayed vector is a cycle, by determinant expansion with a repeated column of ones. By Theorem~\ref{reg} it suffices to obtain the boundaries. Fix an $(r+1)$-set $J$ and apply $\prod_{i\notin J}\partial_{x_i}$ to $\Omega_{N,r}$. The surviving omissions are $I\subset J$. The undifferentiated label in $J\setminus I$ must carry the constant exponent. Expansion there gives, up to a common nonzero scalar, the boundary of $\theta_J\Delta_{[N]\setminus J}$. The signs alternate with the position of the restored label in $J$. On $N-r-1$ labels the Vandermonde generates the required row types by \cite[Theorem F]{H} when $\lambda_3\le1$ and by \cite[Theorem B]{S} when $N-r-1\ge2d-4$. All operations on these remaining labels commute with taking this boundary, since the polynomials do not use the labels of $J$.
\end{proof}

For restriction to $S_n$ write $\Res E_{n+1}$. Adjoining a label multiplies the polynomial factor by $\Sym(V)$. Adjoining a row and taking its linear term gives $U_n$ from the polynomial factor and $-\Sym(V)$ from the exterior factor, since a generator linear in the new row has an arbitrary monomial in the old rows. Thus
\begin{equation}\label{Euler}
             e_1^\perp E_n= [U_n] E_n-\Res E_{n+1}.
\end{equation}

\begin{proof}[Proof of Theorem~\ref{sk}]
In degree $d$ at the stated rows, the cycles at index one on $n+1$ labels are generated by $\Omega_{n+1,1}$ by Corollary~\ref{cycle}. Addition of the coefficients surjects onto $\HH_{n+1}$ in these types by Theorem~\ref{reg} at index zero. Restriction to the subgroup fixing label zero identifies this cycle module with $M_0$ by \cite[Section 5]{S}. Indeed setting $X_0=\theta_0=0$ in the generator gives the determinant for $M_0$ up to sign. The inverse translates the ordinary and inert variables by the negatives of the omitted ones.

Of the $n+1$ summands at index one, the one omitting zero gives $\HH_n$. The other $n$ give $U_n\otimes\HH_n$ by relabelling zero as the omitted label. Consequently
\[
          [M_0]=[\HH_n]+[U_n][\HH_n]-\Res[\HH_{n+1}].
\]
The inert trace identifies $S_0$ with $\Pol_n$ by \cite[Theorem 3.1]{Q} on $\lambda_3\le1$, and by \cite[Theorem A]{S} for $n\ge2d-3$. This is $\HH_n$ on the rows in question by the same generation results used in Corollary~\ref{cycle}. Subtracting gives
\[
             [M_1]=[U_n][\HH_n]-\Res[\HH_{n+1}].
\]
By Theorem~\ref{main}, the harmonic characters on the right agree with the Euler characters in degree $d$, and $[\HH_n]$ agrees with $E_n$ also in degree $d+1$. Equation~\eqref{Euler} gives $[M_1]=e_1^\perp[\HH_n]$ on the stated rows. If $\lambda$ is a hook, every shape obtained by adding one box has third part at most one. On every such shape the trace and generation theorems \cite[Theorem 3.1]{Q}, \cite[Theorem F]{H} give $[S_0]=[\HH_n]$. Skewing proves the assertion for Bergeron's quotient.
\end{proof}
\section{Wreath products}\label{wreath}

Let a finite group $G$ act on a nonzero complex space $U$ of variables. Let $G\wr S_n$ act on the polynomial algebra of $n$ columns, each with algebra $A=\Sym(V\otimes U)$. Write $R_n^G$ for the quotient by the positive invariants of the wreath product. For a group element with permutation cycles $C$, let $g_C$ be the product of the group entries around $C$, ordered as the action on a column after one circuit. Put
\[
       a=\min\{i>0:(U^{\otimes i})^G\ne0\},\qquad
       c=\max(0,a-1).
\]
This minimum exists, for example by taking the orbit product of a nonzero linear form. The use of tensors allows arbitrarily many rows.

\begin{theorem}\label{group}
Through degree $n+c$ the graded trace on $R_n^G$ is
\begin{equation}\label{gctr}
 \prod_C\prod_{x\in X}
        \det\nolimits_U(1-x^{|C|}g_C)^{-1}
          \ \prod_{\alpha\ne0}(1-X^\alpha)^{\dim (A^G)_\alpha}.
\end{equation}
The Koszul complex on the sums over columns of a homogeneous basis of $(A^G)_+$ has zero $j$th homology in degrees $d<n+j+c$ for $j>0$.
\end{theorem}

For the cyclic scalar action of order $m\ge2$ one takes all nonzero $\alpha$ of size divisible by $m$, each with exponent one. This gives an explicit character polynomial through degree $n+m-1$ for $G(m,1,n)$. Eventual character polynomiality in fixed multidegree for these groups was proved by Casto \cite[Corollary 4.3]{Ca}.

\begin{proof}
Taking invariants first under $G^n$ gives $(A^G)^{\otimes n}$. Orbit sums on distinct columns show again that the indicated moments generate. For the range $d\le n$ the proofs of Lemmas~\ref{free}--\ref{fi} work with $V\otimes U$ as column space and this new list of moments. In particular the exterior factors are independent of the label set. For the fresh row the evaluation map becomes
\[
                   (U\otimes A)^G\otimes R_n^G
                   \longrightarrow \bigoplus_{i=1}^n U\otimes R_n^G .
\]
Indeed a generator linear in that row has a coefficient in $(U\otimes A)^G$. To remove the constant coefficient, project the output vector space $U$ onto $U^G$ and sum over $i$. Each nonconstant coefficient after projection is a vector of invariant polynomials in one column, so its sum vanishes. The constant coefficient already lies in $U^G$ and is multiplied by $n$. For positive column degree use the same restriction argument componentwise in $U$. This proves the induction through degree $n$.

For $a\ge2$ put $c=a-1$ and use the extended induction of Theorem~\ref{arbitrary}. The proof on subsets applies verbatim to the invariant generator spaces since taking a row linear preserves their independence in $U\otimes A$. The least degree in the test is $a-1$, so the coefficients have degree at most $n-1$, and the sharper deletion bound there applies. The case of zero labels starts in degrees below $a$. The double complex of Lemma~\ref{move} proves the homological range.

Finally the polynomial trace is the first product in \eqref{gctr} by taking the determinant on each cycle. The exterior sum of the trivial moment generators is the second product.
\end{proof}

\begin{corollary}\label{monomial}
Let $p\mid m$, $p>1$, and $s=m/p$. For $G(m,p,n)$ formula~\eqref{gctr} for the cyclic scalar action, restricted to this subgroup, holds through $\min(n+m-1,ns-1)$. If $ns\le n+m-1$, the character in degree $ns$ is obtained by subtracting the trivial label representation with row character $h_n[h_s[X]]$. In particular for type $D_n$ one subtracts $h_n[X]$ in degree $n$.
\end{corollary}
\begin{proof}
A monomial invariant under the diagonal subgroup has all column degrees congruent modulo $m$ to the same multiple of $s$. Indeed the diagonal subgroup contains opposite scalars in any two columns, and the product of its scalars ranges over the $s$th roots of unity. The first new possibility is degree $s$ in every column. Symmetrizing gives $\Sym^n(\Sym^s V)$. These invariants survive independently in the wreath product quotient since each monomial of the old ideal has degree at least $m$ in some column. In their first degree only scalar multiples must be removed.
\end{proof}

\section{The character in every degree}\label{sec:allrows}

We now give a finite formula beyond the range of \eqref{eq33}. It uses Schur polynomials of products of matrices of order $n$. One may ask for a single row partition, a single multidegree in superspace or the full character. We allow different weights at every order and include the higher diagonal coinvariants in the same calculation.

Put $E=\C^n$ with its usual orthonormal basis $e_i$ and $E_{ij}=e_i e_j^*$. Write $P=\Sym(V\otimes E)$, $\mathcal A$ for the ideal of alternants and $J_c$ for the ideal of
\[
       \sum_{i=1}^n c_{b,i} h(X_i)\qquad
           (h\text{ homogeneous of degree }b>0).
\]
A zero list omits the corresponding order. Several lists at one order are allowed by summing their contributions below. Take a subgroup $G\le S_n$ preserving the lists. For $k\ge0$ consider
\[
    R^{(k+1)}(c)=\sgn^k\otimes\mathcal A^k/J_c\mathcal A^k .
\]
For unit weights these are the higher diagonal coinvariants in \cite[Theorem G]{H}. In particular $k=0$ gives the defining invariant quotient. The same notation on a superspace uses signed permutations of tensor positions.

\subsection{A formula with matrices of order \texorpdfstring{$n$}{n}}

Fix $D\ge0$. Write $[B]$ for a formal matrix symbol, with $[B][C]=[BC]$. In formulas of degree $D$, coefficient extraction $[t^b]$ on these symbols acts after extending every homogeneous degree-$D$ polynomial in the matrix entries linearly to the symbols. Equivalently interpolate at $D+1$ distinct scalars. For $\pi=(\pi_1,\ldots,\pi_k)\in S_n^k$ put
\[
 B_\pi=I+\sum_{i=1}^k\pi_i,\qquad
 w_\pi=(n!)^{-k}\prod_{i=1}^k\sgn(\pi_i),
\]
using permutation matrices. Define
\begin{align}
 A_k&=\sum_\pi w_\pi[B_\pi],\nonumber\\
 C_k&=\sum_\pi w_\pi \sum_{b=1}^D\sum_{i,j=1}^n
     c_{b,i}\overline{c_{b,j}}\,[t^b][B_\pi+tE_{ij}].\label{letters}
\end{align}
For weights $c_i$ independent of the order the inner sum simplifies to
$\sum_{i,j}c_i\overline{c_j}([B_\pi+E_{ij}]-[B_\pi])$.
In particular $A_0=[I]$.

For $\lambda\vdash D$, an irreducible $G$-character $\chi$ and a linear combination $L$ of symbols, define
\begin{align*}
  p_l(L)&=\frac1{|G|}\sum_{g\in G}\overline{\chi(g)}\sgn(g)^k
               s_\lambda\big([g]L^l\big),\\
  a_0(L)&=1,\qquad
  j a_j(L)=\sum_{l=1}^j(-1)^{l-1}a_{j-l}(L)p_l(L),\\
  d(L)&=\deg_z\sum_{j=0}^{s_\lambda[1^n]}a_j(L)z^j .
\end{align*}
Here $s_\lambda([B])$ is the Schur polynomial in the eigenvalues of $B$, evaluated \emph{linearly} on sums of symbols. It can be computed on cycle types $\rho\vdash D$ as $\sum_\rho (\chi^\lambda(\rho)/z_\rho)\prod_{i\in\rho}\operatorname{tr}(B^i)$.

\begin{maintheorem}\label{allrows}
In every row shape and every degree the multiplicity of $\mathbb S_\lambda V\otimes\chi$ in $R^{(k+1)}(c)$ is
\begin{equation}\label{rankformula}
                      d(A_k)-d(C_k).
\end{equation}
In particular for $k=0$ it is $p_0([I])-d(C_0)$. If $V$ has commuting alphabet $X$ and exterior alphabet $Y$, multiply these multiplicities by
\[
             s_\lambda[X-\varepsilon Y]
                =\sum_{\nu\subseteq\lambda}s_\nu[X]s_{\lambda'/\nu'}[Y],
             \qquad p_i[\varepsilon]=(-1)^i ,
\]
and sum over $\lambda$. The same calculation gives a projector onto representatives of the quotient. For unit weights only $D\le(k+1)n(n-1)$ is needed.
\end{maintheorem}

The bound on the number of matrices in a product depends on the shape. The order of each matrix is independent of $D$, of the number of alphabets and of $k$. The word sum can be large. One can also perform the recursion on the multiplicity spaces if they are smaller.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.12cm,y=1.02cm,>=Latex,font=\small]
\definecolor{ink}{HTML}{145476}
\definecolor{redb}{HTML}{9E431D}
\foreach \i/\a/\b in {1/1/1,2/3/2,3/2/2,4/3/2,5/1/3,6/2/2,7/3/2,8/1/3}{
 \node at (\i,2.7){$\i$};
 \node (u\i) at (\i,1.97){$\a$};
 \node (v\i) at (\i,0){$\b$};
}
\node[anchor=east] at (.4,2.7){position};
\node[anchor=east] at (.4,1.97){input};
\node[anchor=east] at (.4,0){output};
\foreach \i in {1,3,6}{\draw[->,gray] (u\i)--node[fill=white]{$I$}(v\i);}
\foreach \i in {2,4,7}{\draw[->,redb,thick] (u\i)--node[fill=white]{$E_{23}$}(v\i);}
\foreach \i in {5,8}{\draw[->,ink,thick] (u\i)--node[fill=white]{$\pi$}(v\i);}
\draw[redb,rounded corners] (1.59,-.45) rectangle (2.41,2.37);
\draw[redb,rounded corners] (3.59,-.45) rectangle (4.41,2.37);
\draw[redb,rounded corners] (6.59,-.45) rectangle (7.41,2.37);
\node at (4.45,-1.08){$[t^3](I+\pi+t E_{23})^{\otimes 8}$,\qquad $\pi=(132)$};
\end{tikzpicture}
\caption{One summand for a cubic moment and an alternating factor. Positions $2,4,7$ test for three equal labels and replace them together. Positions $5,8$ receive the same permutation. Summing with its sign projects those positions onto alternants.}
\end{figure}

\begin{proof}
Polarize the rows, assigning the $D$ distinct letters to tensor positions. The multilinear part is $E^{\otimes D}$. A monomial has one label in each position. The multilinear part of a product is the sum over allocations of its positions to the factors, and these products span because taking the multilinear coefficient commutes with multiplication in disjoint letters.

Act by $[B]\mapsto B^{\otimes D}$. In $A_k$ expand the tensor power by choosing $I$ or one of the $k$ permutations independently at each position. With the choices fixed the sums over permutations are orthogonal projections onto the sign subspaces on their respective sets of positions. They commute because these sets are disjoint. The identity positions are unrestricted. Thus $A_k$ acts by a sum of positive semidefinite maps whose images together span the multilinear part of $\mathcal A^k$. The image of the sum is that span, by taking orthogonal complements of the kernels.

In $C_k$ take in addition the $b$ positions occupied by $tE_{ij}$. On these positions we obtain
\[
  \sum_{i,j}c_{b,i}\overline{c_{b,j}}E_{ij}^{\otimes b}
   = v_b v_b^*,\qquad v_b=\sum_i c_{b,i}e_i^{\otimes b}.
\]
This is the polarized moment with an immaterial choice of normalization. The other positions give the preceding projections. The sum is again positive semidefinite and its image is the multilinear part of $J_c\mathcal A^k$.

Both maps commute with the permutation of positions and with $G$. By Schur--Weyl duality the block on the Specht type $\lambda$ is obtained by evaluating the symbols on $\mathbb S_\lambda E$. Taking the $\chi$-multiplicity space, with the sign twist included, gives $p_l$ as the trace of its $l$th power. Newton's identities give the polynomial $\prod_i(1+z\xi_i)$ on the eigenvalues of this block. Its degree counts the nonzero eigenvalues, with multiplicity. Their number is at most $s_\lambda[1^n]$. The difference of the two image dimensions proves \eqref{rankformula}.

For $L=A_k,C_k$ put $h=d(L)$ on the block in question. The polynomial
\[
                Q_L(x)=\sum_{i=0}^h (-x)^i a_{h-i}(L)/a_h(L)
\]
has value one at zero and vanishes on every nonzero eigenvalue. Thus $Q_{C_k}(C_k)-Q_{A_k}(A_k)$ is the orthogonal projector onto the desired representatives. The two projections are nested. Applying it to a spanning set and retaining successive independent images gives a basis. For $k=0$ one obtains the harmonics for the Hermitian pairing. Multiplication of representatives followed by projection computes the product in the graded algebra over all $k$.

Tensoring over $\C[S_D]$ with $V^{\otimes D}$ is exact and takes the polarized product spaces to their ordinary or signed counterparts. This proves the superspace assertion, including zero row dimensions. Finally, at unit weights in ordinary rows the polynomial $\prod_i(T-h(X_i))$ for a linear form $h$ gives $h(X_i)^n=0$ modulo $J$. Polarization kills every degree-$n$ product in that label. Hence $P/J$ is supported through degree $n(n-1)$. Lifts of its sign component generate $\mathcal A$ as an ideal. Indeed homogeneous lifts of $P/J$ generate $P$ over the invariant ring by graded induction, and one can project to sign. Use $k$ such generators and one element of $P/J$. The resulting bound passes to every superspace by polarization.
\end{proof}

\begin{corollary}\label{allfirst}
For $|\lambda|=n+1$ the full multiplicity at $(\lambda,\mu)$ in $H_1K([n])$ is
\[
  p_0([I])-d(C_0)
   -[s_\lambda[X]s_\mu[Z]]\,
         h_n[Z\Omega[X]]\prod_{b\ge1}\left(\sum_{i\ge0}(-1)^i e_i[h_b[X]]\right)
\]
using $G=S_n$, unit weights and $\chi=\chi^\mu$. In every degree the same difference gives the alternating sum $\sum_{i>0}(-1)^{i-1}[H_iK]$ on that pair.
\end{corollary}
\begin{proof}
The second term after the multiplicity is extracted from the Euler series of the moment complex. Apply \eqref{moment} in degree $n+1$.
\end{proof}

\subsection{Weights and a direct calculation in exterior degrees}

For $k=0$ a fixed multidegree can be treated without expanding in row partitions. In the word trace use
\[
  [X^\alpha Y^\beta]
     \frac{\prod_{y\in Y}\det(I+yB)}
           {\prod_{x\in X}\det(I-xB)}
\]
in place of $s_\lambda([B])$ and take the value at the identity as the degree bound for Newton's identities. It is the trace on the tensor product of the indicated symmetric and exterior powers. The choice of basis and the projection above commute with the symmetries in like positions. Independent numerical degrees or integer gradings are obtained by substitution in this series. With separate weights for each monomial, take independent parameters $t_l$ in the factors for the rows. Replace $B$ there by $I+t_l E_{ij}$, extract the exponent vector of the moment in these parameters and sum over the ordered pair $i,j$ with its two weights as in \eqref{letters}. This is the same disjoint-position calculation after symmetrizing or alternating in each row.

For fixed $G$ and fixed weights on the unweighted comparison module, the equality test on a specified multiplicity is explicit. For example, if $h$ is the degree for $C_0$ at unit weights restricted to $G$, equality at $c$ holds precisely when $a_h(C_0)>0$ and $a_{h+1}(C_0)=0$, with coefficients beyond the bound set to zero. Indeed all eigenvalues are nonnegative. These are polynomials in the real and imaginary parts, and each positive coefficient is a sum of squared minors by Cauchy--Binet. Thus one can determine every locus of a prescribed multiplicity even when the weighted algebra is infinite dimensional. On the locus of equal rank the block projectors are real analytic. The underlying quotient bundles are algebraic, by the constant rank criterion applied to the product maps.

If $c_{b,i}=c_i$ and no nonempty subsum vanishes, this is a finite simultaneous test over all row alphabets. In one row the first $n$ moments form a homogeneous system of parameters, by interpolation at the distinct nonzero coordinates. They are regular, so the quotient vanishes above $N=\binom n2$. Substitution of a linear form in all rows and polarization kills degree $N+1$ in any one label. Consequently $D\le nN$ suffices for $k=0$. A vanishing subsum gives an entire affine line of solutions already in one even row. This characterizes finiteness whenever an even row is present. For a calculation on the vanishing-subsum locus by zero-sum blocks, see \cite{Resonant}. The growth statements here use the finite quotient hypothesis throughout.

One can reduce the matrix order when the linear relations are present. Project $E$ orthogonally onto their complement $W$. In \eqref{letters} for $k=0$ omit order one, work on $W$, and replace $E_{ij}$ by $(\operatorname{pr}_W e_i)(\operatorname{pr}_W e_j)^*$. This computes the same quotient because it first divides out the linear relations. In particular one common nonzero list reduces the order to $n-1$.

\section{All powers of the alternating ideal}\label{sec:allpowers}

There is a second way to use the character calculation when the power is unbounded. In the next theorem $m=k+1$. We use weights $c_i$ independent of order, with the unit weights included.

\begin{maintheorem}\label{allpowers}
Fix $n$ and $G\le S_n$. On the locus of $G$-invariant weights with every nonempty subsum nonzero, there is an effective finite partition into constructible sets on each of which the characters of $R^{(m)}(c)$ are constant simultaneously for every $m$ and every superspace. For each such set and each irreducible $G$-character $\chi$ the multiplicities as functions of $(m,\lambda)$ are finite sums of counts
\begin{equation}\label{countall}
  \#\{a\in\N^h:(m-1,\lambda)=u+\textstyle\sum_i a_i v_i\}
\end{equation}
with nonnegative vectors and positive first coordinate in every $v_i$. Thus the occurrence set, and the set of multiplicities at least any prescribed integer, are effectively semilinear. One can decide equality of two such character families for all powers and alphabets at once.
\end{maintheorem}

\begin{proof}
Use $n$ ordinary rows. This detects every row functor by the Cauchy identity because the label space has dimension $n$. Write $P$ for the resulting polynomial ring. Choose a finite, row-equivariant generating space $U$ for $\mathcal A$ consisting of alternants, for example all alternants up to the degree bound in Theorem~\ref{allrows}. The Rees algebra
\[
         \mathcal R=\bigoplus_{k\ge0} \mathcal A^k z^k\subset P[z]
\]
is the image of $P\otimes\Sym U$ sending $u$ to $uz$. Give $z$ label character sign, so $uz$ has trivial label action. Dividing by $J_c\mathcal R$ gives the desired spaces with their twists. On every fibre this is finite over $\Sym U$ because $P/J_c$ is finite dimensional. For $J_c$ it suffices to impose orders through $n$. For a linear form use the recurrence with characteristic polynomial $\prod_i(T-h(X_i))$ starting in order $n+1$, then polarize.

Eliminate $z$ to present $\mathcal R$ and add these moment generators. On an irreducible parameter set perform division over its function field, taking a term order fixed in advance. All the finitely many divisions certifying generation, leading terms and reductions of the critical pairs remain valid after inverting a common nonzero denominator, including the leading coefficients. Use the same procedure on the irreducible components of the complement. Noetherian induction gives finitely many strata. For label characters one may perform this calculation on each isotype. In detail one can replace the polynomial variables of $P$ by the finitely many monomials through degree $n\binom n2$ as module generators over $\Sym U$, by eliminating higher powers using the moment relations. A presentation on these generators is obtained by module elimination, with the same specialization test. Use a basis adapted to $G$ and to the row torus and project onto each multiplicity space. The coefficient variables $U$ have trivial $G$-action. All operations respect the row torus and the power grading, so constancy of standard monomials gives the simultaneous assertion.

To see positivity in \eqref{countall}, take highest weight vectors for the row group in one such fibre. The resulting module is finite over a finitely generated multigraded algebra. Here are the details. Introduce the algebra $D=\bigoplus_\lambda \mathbb S_\lambda(V)^*$ with Cartan multiplication. It is generated by the fundamental exterior powers, since each Cartan projection is onto. One realization uses the minors on the initial columns of a variable matrix, with the column degrees recording $\lambda$, by Cauchy and the highest weight line on the column side. Take row $\GL(V)$-invariants after tensoring $\Sym U$ and the multiplicity module with $D$. Reductive finite generation gives both assertions, using the square-zero extension for the module. Invariants in power degree zero in the algebra are just the constants. Choose homogeneous generators of positive power degrees and use a polynomial ring on those generators. For each module generator the standard monomials of the initial module split into disjoint sets with some exponents fixed and the others free above lower bounds. Indeed in each coordinate separate values below the greatest forbidden exponent from the remaining interval. Reading off degrees gives \eqref{countall}.

For effectivity, one need not bound the degrees of invariant generators. The standard monomials over $\Sym U$ already give a rational torus series. Multiply by $\prod_{i<j}(1-x_j/x_i)$ and keep dominant exponents. By the Weyl formula this gives the multiplicity series. Its computation uses lattice points of rational polyhedra, imposing dominance on the monomial exponents. For instance homogenize the inequalities, triangulate the pointed cone in the nonnegative exponent variables and the homogenizing coordinate, sum over fundamental parallelepipeds with inclusion-exclusion on common faces, and take homogenizing degree one. Enumerate finite lists in \eqref{countall}, comparing rational series by clearing denominators. Existence proves termination. For a threshold $b$, require $b$ distinct solutions with their summand indices, a Presburger condition. Equality of families is rational series equality for each label.
\end{proof}

For unit weights this includes the coefficients unseen by the rectangular Delta equations. In fact, the equations of \cite[Theorem G]{H} determine the coefficients with $\lambda_3\le m$ by successive subtraction in increasing tail size. In two letters $s_{\lambda/\kappa}$ vanishes unless $\kappa$ contains the tail below the second row. At equality the coefficient is $s_{(\lambda_1,\lambda_2)}$. For $\lambda_3>m$ the entire rectangle gives zero on this constituent. Formula \eqref{rankformula} and the series of Theorem~\ref{allpowers} compute that part as well. More generally for any skew $s_\kappa^\perp$ its two-letter character at label $\chi$ is the sum of \eqref{rankformula} times $s_{\lambda/\kappa}(q,t)$. The restriction on $\kappa$ in the complementary Delta operator remains essential to that description.

\begin{corollary}\label{tamari}
For each $n$ the trivariate character conjecture of Bergeron and Pr\'eville-Ratelle \cite[Conjecture 2]{BPR12} for every positive power is decidable by one finite computation. At each cycle type the disagreement set of powers is either finite or cofinite, with a computable threshold. For $n\ge2$ the polynomial giving every irreducible multiplicity for all sufficiently large $m$ has degree at most $3(n-1)-1$.
\end{corollary}
\begin{proof}
Use three ordinary rows and forget the row grading. The algebra of coefficients $\Sym U$ is standard graded in $k$ and has trivial label action. Thus each multiplicity series has denominator $(1-z)^{\dim U}$. A numerator of degree $b$ gives a polynomial in $k$ from $k=b$ onwards by the binomial formula. The trace predicted on cycle type $\rho$ is
\[
 (-1)^{n-\ell(\rho)}(mn+1)^{\ell(\rho)-2}
                     \prod_{i\in\rho}\binom{(m+1)i}{i}.
\]
It too is polynomial, since for a single part the apparent denominator cancels. Compare polynomials, their integral roots and the finite prefix.

For the degree bound split off the three means. An alternating polynomial expands in the means with alternating coefficients in the centred variables, and the means belong to $J$. Thus the quotient can be taken in the polynomial ring of dimension $3(n-1)$. Its Rees algebra is a domain of dimension $3(n-1)+1$, by adjoining the power parameter in its fraction field. The ideal of moments contains a nonzero polynomial in this ring. The quotient has dimension at most $3(n-1)$, giving the bound by Hilbert--Serre.
\end{proof}

\needspace{6\baselineskip}

\subsection*{Open question}
Does \eqref{pred} hold at $m=1$ for every $n$?

\par\medskip\noindent\textbf{Companion proofs.}
The source archive includes the cited arguments in \texttt{anc/proofs}.
The file names use the bibliography keys \texttt{Old}, \texttt{Q}, \texttt{S}.

\end{document}